\documentclass[11pt,letterpaper]{article}
\usepackage[left=1in,right=1in,top=0.94in,bottom=0.94in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm}
\usepackage{newtxtext,newtxmath}
\usepackage{microtype}
\usepackage{xcolor}
\definecolor{linkblue}{HTML}{274D73}
\usepackage[colorlinks=true,allcolors=linkblue]{hyperref}
\hypersetup{pdftitle={Blue-Cluster Density Imbalance Characterizes Overlap Order in the Edwards\textendash Anderson Spin Glass},pdfauthor={Yan Ru Pei},pdfkeywords={Edwards-Anderson model, spin glass, overlap order, CMR percolation, cluster density}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\E}{\mathbb E}
\newcommand{\Z}{\mathbb Z}
\newcommand{\ind}{\mathbf 1}
\newcommand{\I}{\mathcal I}
\newcommand{\Gibbs}[2]{\langle #1\rangle_{#2}}
\newcommand{\oddsum}{\sum_{F\ {\rm odd}}}
\newcommand{\evensum}{\sum_{F\ {\rm even}}}
\title{\bfseries Blue-Cluster Density Imbalance Characterizes\\ Overlap Order in the Edwards--Anderson Spin Glass}
\author{Yan Ru Pei\\[-1pt]{\small Independent researcher}}
\date{November 22, 2026\quad{\small\href{https://doi.org/10.5281/zenodo.24455533}{doi:10.5281/zenodo.24455533}}}
\begin{document}
\maketitle
\begin{abstract}
For two replicas of the zero-field Edwards--Anderson spin glass on \(\Z^d\), let \(Q\) be the spatial spin overlap and \(D\) the difference between the densities of sites in infinite Chayes--Machta--Redner blue clusters of positive and negative overlap. For nontrivial symmetric iid real couplings and \(0<\beta<\infty\), every subsequential periodic infinite-volume limit satisfies \(\E[Q^2]>0\) if and only if \(\E[D^2]>0\). Earlier work of the author proved that imbalance implies overlap order. For the converse, we show that, conditional on the vertex set of a finite blue cluster, the expected product of its overlap sign with the overlap at any exterior site is nonpositive. Single-site clusters give \(\E[Q(Q-D)]<0\) whenever \(\E[Q^2]>0\). For unit coupling magnitudes, \(\E[QD]\ge\coth(2d\beta)\E[Q^2]\). Whether positive-temperature overlap order occurs on the lattice remains open.
\end{abstract}

\section{Overlap order and blue clusters}

Sample two independent spin configurations in the same coupling realization. At a site \(x\) their overlap \(q_x\) is \(+1\) if the spins agree and \(-1\) if they disagree. A blue bond in the Chayes--Machta--Redner (CMR) representation joins sites of equal overlap \cite{CMR}. This gives two ways to measure an imbalance between agreement and disagreement: count all sites, or count only sites in infinite blue clusters. Do the two measurements detect the same order?

Machta, Newman and Stein proposed unequal blue-cluster densities as a geometric signature of the spin-glass phase and studied the three-dimensional Edwards--Anderson model numerically \cite{MNS-EA}. For the Sherrington--Kirkpatrick model they proved that the two largest CMR blue-cluster densities approach \((1+|Q|)/2\) and \((1-|Q|)/2\) in probability \cite[Theorem~1]{MNS-SK}. On a lattice of fixed degree, finite blue clusters persist even at low temperature: at any site, all incident activation trials can fail. Their \emph{signed} mass is therefore the term to understand.

Write \(D=D_+-D_-\) for the density difference on infinite blue clusters. Let \(S\) be the fraction of all sites in positive-overlap finite clusters minus the fraction in negative-overlap finite clusters. Then \(Q=D+S\). The author proved previously that \(\E[D^2]>0\) implies \(\E[Q^2]>0\) in a periodic infinite-volume limit \cite[Corollary~6.4]{Pei}. We show that \(\E[QS]<0\) whenever \(\E[Q^2]>0\). Each finite cluster shape contributes with a definite sign once the second site lies outside the cluster. The converse therefore requires only positivity of the overlap second moment.

\subsection*{The model and the infinite-volume observables}

Fix \(d\ge1\), \(0<\beta<\infty\), and a nontrivial symmetric law on \(\mathbb R\). On the nearest-neighbor torus \((\Z/L\Z)^d\), \(L\ge3\), assign independent couplings \(J_e\) with this law. Given \(J\), sample \(\sigma,\tau\) independently from the zero-field Ising law with weight proportional to \(\exp(\beta\sum_{e=uv}J_e\sigma_u\sigma_v)\). An edge \(e=uv\) is satisfied by \(\sigma\) when \(J_e\sigma_u\sigma_v>0\). Conditional on the replicas and the couplings, independently open each doubly satisfied edge in blue with probability \(1-e^{-4\beta|J_e|}\). All other edges are nonblue.

Let \(\nu\) be any joint local subsequential limit of the disorder, spins and blue bonds on these tori as \(L\to\infty\), with \(d,\beta\) fixed. The law includes the disorder average and is translation invariant. Write \(C(x)\) for the blue cluster at \(x\) and \(\I\) for the translation-invariant sigma-field. With \(o\) the origin, define
\begin{align}
 Q&=\E_\nu[q_o\mid\I],&
 D_\pm&=\E_\nu[\ind_{\{q_o=\pm1,\ |C(o)|=\infty\}}\mid\I], \nonumber\\
 D&=D_+-D_-,&
 S&=\E_\nu[q_o\ind_{\{|C(o)|<\infty\}}\mid\I]. \label{def:densities}
\end{align}
By the cube ergodic theorem these are almost-sure and \(L^2\) limits of spatial averages in the law \(\nu\). Each \(D_\pm\) counts all infinite blue sites in its overlap sector, including the case of an empty sector. The definitions require no hypothesis on the number of infinite clusters. Reversing one replica preserves \(\nu\) and negates \(Q,D,S\).

\begin{theorem}\label{thm:main}
In every limit \(\nu\) just defined,
\begin{equation}
 \E_\nu[Q^2]>0\quad\Longleftrightarrow\quad \E_\nu[D^2]>0. \label{eq:iff}
\end{equation}
If \(\E_\nu[Q^2]>0\), then \(\E_\nu[QS]<0\) and
\(\E_\nu[D^2]\ge \E_\nu[QD]^2/\E_\nu[Q^2]>\E_\nu[Q^2]\).
If \(|J_e|\le b\) almost surely for some \(b>0\), then
\begin{equation}
 \E_\nu[QD]\ge\coth(2d\beta b)\,\E_\nu[Q^2],
 \qquad
 \E_\nu[D^2]\ge\coth^2(2d\beta b)\,\E_\nu[Q^2]. \label{eq:quant}
\end{equation}
\end{theorem}

\section{The overlap outside a specified blue cluster}

Let \(G=(V,E)\) be a finite simple graph. Hold its finite real couplings fixed. Write \(\mathbf E_{G,J}\) for expectation over the two replicas and blue bonds, \(Z_G\) for the one-replica partition function and \(\langle\cdot\rangle_G\) for the one-replica spin expectation. Put \(k_e=\beta|J_e|\) and \(t_e=\tanh k_e\).

\begin{lemma}\label{lem:cut}
Let \(o\in A\subsetneq V\), \(y\notin A\), and \(H=G[V\setminus A]\). Denote the edges crossing from \(A\) to \(H\) by \(\delta A\) and the exterior endpoint of \(e\in\delta A\) by \(v_e\). For \(F\subseteq\delta A\) put \(t_F=\prod_{e\in F}t_e\) and \(X_F=\prod_{e\in F}\sigma_{v_e}\), with multiplicity when endpoints coincide. If \(\mathbf P_{G,J}(C(o)=A)>0\), then
\begin{equation}
 \mathbf E_{G,J}[q_o q_y\mid C(o)=A]
 =-\frac{\oddsum t_F\Gibbs{\sigma_y X_F}{H}^{\,2}}
          {\evensum t_F\Gibbs{X_F}{H}^{\,2}}. \label{eq:ratio}
\end{equation}
Here odd and even refer to \(|F|\). In particular,
\(\mathbf E_{G,J}[q_o q_y\ind_{\{C(o)=A\}}]\le0\) for every such \(A,y\), including when the event has zero probability.
\end{lemma}

\begin{proof}
Multiply the two-replica Boltzmann weight of each cut edge by its probability of being nonblue. If both replicas satisfy \(e\), the result is \(e^{2k_e}e^{-4k_e}=e^{-2k_e}\). Two dissatisfactions give \(e^{-2k_e}\) as well. One satisfaction gives weight \(1\). Thus, for \(e=uv\), the nonblue edge weight equals
\begin{equation}
 e^{-k_e}\exp(-k_e q_uq_v)
   =e^{-k_e}\cosh k_e\,(1-t_e q_uq_v). \label{eq:vacant}
\end{equation}
At \(J_e=0\) both sides are \(1\). This calculation sums over red and vacant possibilities if the full CMR coloring is used.

The event \(C(o)=A\) requires internal blue connectivity of \(A\) and a nonblue cut. Internal connectivity forces \(q\equiv s\) on \(A\). Reversing \(\tau\) throughout \(A\) shows that the internal spin and bond sum has the same value for both choices of \(s\). After inserting \eqref{eq:vacant} on the cut, the internal sum depends on no exterior spin. All exterior blue bonds can be summed freely.

Consequently the conditional law of \(s\) and the exterior spin pair has density proportional to
\[
 \prod_{e\in\delta A}(1-s\,t_e q_{v_e})
\]
relative to a fair sign \(s\) and two independent Gibbs replicas on \(H\), with free boundary along the cut. In the denominator of the conditional expectation, summing over \(s\) selects even subsets of cut edges. In the numerator the insertion \(sq_y\) selects odd subsets and leaves a minus sign. The product of overlaps has reference expectation \(\langle X_F\rangle_H^2\) in the first case and \(\langle\sigma_y X_F\rangle_H^2\) in the second. This gives \eqref{eq:ratio}. The empty subset contributes \(1\) to the denominator, and every coefficient \(t_F\) is nonnegative.
\end{proof}

\begin{lemma}\label{lem:star}
Let \(y\ne o\) and \(h_o=\sum_{e\ni o}k_e>0\). Then
\begin{equation}
 -\mathbf E_{G,J}[q_o q_y\ind_{\{C(o)=\{o\}\}}]
 \ \ge\ \frac{2}{e^{2h_o}-1}\,\Gibbs{\sigma_o\sigma_y}{G}^{\,2}. \label{eq:singleton}
\end{equation}
\end{lemma}

\begin{proof}
Take \(A=\{o\}\), \(H=G-o\), and put \(P=\prod_{e\ni o}\cosh k_e\), \(K=2PZ_H/Z_G\). For subsets of the incident edges let \(m_F=\langle\sigma_y X_F\rangle_H\) and \(\epsilon_F=\prod_{e\in F}\operatorname{sgn}J_e\), with an arbitrary sign at zero. In one replica the factors incident to \(o\) are \(\cosh k_e(1+\operatorname{sgn}(J_e)t_e\sigma_o\sigma_{v_e})\). Summing over \(\sigma_o\) with the insertion \(\sigma_o\sigma_y\) gives
\begin{equation}
 \Gibbs{\sigma_o\sigma_y}{G}=K\oddsum \epsilon_F t_F m_F. \label{eq:ordinary-star}
\end{equation}
In two replicas the singleton event makes every incident edge nonblue. Equation~\eqref{eq:vacant} supplies the factor \(e^{-h_o}P\), and each sign \(s\) is realized by two root spin pairs. Keeping the original normalization \(Z_G^{-2}\) gives
\begin{align}
 -\mathbf E_{G,J}[q_o q_y\ind_{\{C(o)=\{o\}\}}]
 &=4e^{-h_o}P(Z_H/Z_G)^2\oddsum t_Fm_F^2 \nonumber\\
 &=K^2(e^{-h_o}/P)\oddsum t_Fm_F^2. \label{eq:blue-star}
\end{align}
Weighted Cauchy--Schwarz in \eqref{eq:ordinary-star} bounds the squared sum by
\((\sum_{F\ {\rm odd}}t_F)(\sum_{F\ {\rm odd}}t_Fm_F^2)\).
Taking the odd part of \(\prod_{e\ni o}(\cosh k_e\pm\sinh k_e)\) gives
\(P\sum_{F\ {\rm odd}}t_F=\sinh h_o\). Comparison with \eqref{eq:blue-star} yields \eqref{eq:singleton}, since \(e^{-h_o}/\sinh h_o=2/(e^{2h_o}-1)\).
\end{proof}

\section{Passage to a periodic limit}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Suppose first that \(|J_e|\le b\) and put \(\gamma=2/(e^{4d\beta b}-1)\). On each torus \(h_o\le2d\beta b\). The coefficient in \eqref{eq:singleton} is decreasing in \(h_o\). If \(h_o=0\), the root spin is independent of the other spins and both sides with coefficient \(\gamma\) vanish. Thus \eqref{eq:singleton} holds with the deterministic coefficient \(\gamma\) for every disorder realization.

Average the two lemmas over the disorder on the torus. Replica independence there identifies \(\langle\sigma_o\sigma_y\rangle_G^2\) with \(\mathbf E_{G,J}[q_o q_y]\). For fixed finite connected \(A\) and fixed \(y\notin A\), the event \(C(o)=A\) depends only on internal and cut edges. Hence all the resulting inequalities pass by local convergence to \(\nu\).

In this infinite-volume law, partition the event \(|C(o)|<\infty\) according to its vertex set \(A\). The sum of the absolute expectations is at most one, since the events are disjoint. When \(y\in A\), the overlap product equals one. For \(y\notin A\), every term is nonpositive by Lemma~\ref{lem:cut}, with the singleton satisfying the stronger bound in Lemma~\ref{lem:star}. For \(y\ne o\) this gives
\begin{equation}
 \E_\nu[q_o q_y\ind_{\{|C(o)|<\infty\}}]
 \le \nu(y\in C(o),\,|C(o)|<\infty)-\gamma\,\E_\nu[q_o q_y]. \label{eq:spatial}
\end{equation}
Average over \(y\) in cubes \(\Lambda_n=[-n,n]^d\cap\Z^d\). The omitted origin contributes \(O(|\Lambda_n|^{-1})\). The first term on the right averages to
\[
 \E_\nu\!\left[\ind_{\{|C(o)|<\infty\}}\,
           \frac{|C(o)\cap\Lambda_n|}{|\Lambda_n|}\right]\longrightarrow0
\]
by bounded convergence. The mean ergodic theorem gives \(|\Lambda_n|^{-1}\sum_{y\in\Lambda_n}q_y\to Q\) in \(L^2(\nu)\). Pairing with the bounded root observable on either side of \eqref{eq:spatial} and using \eqref{def:densities} gives
\begin{equation}
 \E_\nu[QS]\le-\gamma\,\E_\nu[Q^2]. \label{eq:projection}
\end{equation}
Since \(D=Q-S\) and \(1+\gamma=\coth(2d\beta b)\), this proves the first bound in \eqref{eq:quant}. Cauchy--Schwarz gives the second.

For unbounded finite couplings, let \(M>0\) be a continuity point of the distribution of \(h_o\). Use \eqref{eq:singleton} with coefficient \(2/(e^{2M}-1)\) on \(h_o\le M\), and the sign in Lemma~\ref{lem:cut} on the complement. The cutoff involves disorder alone, so the squared single-replica correlation with this cutoff is still a two-replica observable on the torus. Its only possible discontinuity in the coupling variables is at \(h_o=M\). Local convergence, the same partition of the finite-cluster event, and the same spatial average therefore give
\[
 -\E_\nu[QS]\ \ge\ \frac{2}{e^{2M}-1}
       \E_\nu[q_oQ\ind_{\{h_o\le M\}}].
\]
Along continuity points tending to infinity, the expectation on the right tends to \(\E_\nu[q_oQ]=\E_\nu[Q^2]\). If this is positive, some finite \(M\) already gives \(\E_\nu[QS]<0\). The strict second-moment comparison follows from \(D=Q-S\) and Cauchy--Schwarz.

This proves the implication from overlap order to imbalance. For the reverse implication, \(\E_\nu[D^2]>0\) is equivalent to \(\nu(D_+\ne D_-)>0\), the hypothesis of \cite[Corollary~6.4]{Pei}. To clarify its moment assumptions, the order part uses two steps. Approximating \(D\) by bounded, signed finite-radius blue-arm observables gives a finite odd spin monomial with positive overlap second moment \cite[Proposition~6.2 and Appendix~F]{Pei}. The comparison of that monomial to the site overlap \cite[Proposition~6.3, Eq.~(40)]{Pei} uses positive probability in a bounded interval of nonzero coupling magnitudes and a tail error tending to zero. Both steps apply to every nontrivial symmetric law on finite real couplings, including laws with an atom at zero. The finite first moment in the pressure conclusion of that corollary is unnecessary here.
\end{proof}

For unit magnitudes, \eqref{eq:quant} holds with \(b=1\), including at \(\beta=a/\sqrt{2d}\) for fixed \(a>0\). At that scale the coefficient in the first bound is \(\coth(a\sqrt{2d})\), which tends to one as \(d\) grows. At each fixed \(d\) it is strictly greater than one. In particular, an ordered periodic limit cannot satisfy the SK density identity \(D=Q\) almost surely. The equivalence \eqref{eq:iff} concerns ensemble second moments, with the thermodynamic limit taken before the spatial averages in \eqref{eq:spatial}.

\paragraph{AI assistance.} The author posed the converse problem and suggested controlling the signed finite-cluster contribution relative to the overlap. OpenAI Codex was used to derive the cut argument and draft the text. A separate AI session checked the mathematical argument.

\end{document}